\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Vanishing of algebraic K-groups through degree 120},pdfauthor={Chung Pang Mok and Huimin Zheng}}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\title{Vanishing of $K_{4m}(\mathbb{Z})$ through degree $120$}

\author{Chung Pang Mok}
\author{Huimin Zheng}
\date{23 November 2026}
\subjclass[2020]{Primary 19D50; Secondary 11R18}
\keywords{Algebraic K-theory, Selmer groups, Hecke operators, definite unitary groups, cyclotomic class groups}

\begin{document}

\begin{abstract}
We establish the unconditional vanishing of the algebraic $K$-groups $K_{4m}(\mathbb{Z}) = 0$ for all integers $1 \le m \le 30$, where the foundational initial cases $K_4(\mathbb{Z}) = 0$ and $K_8(\mathbb{Z}) = 0$ are classical theorems of Rognes and of Dutour Sikiri\'c, Elbaz-Vincent, Kupers, and Martinet. For each remaining weight in this range, the argument combines classical cyclotomic and \'etale cohomological reductions at small and excluded primes with the pointwise strict Selmer bound from the Lean work of Alp\"oge and Claude. The admissible witnesses may vary with the chosen Frobenius. We apply exact Hecke determinant tests at each probe and eliminate all remaining odd torsion primes.
\end{abstract}

\maketitle

\section{Introduction}

By Quillen's finite generation theorem \cite{quillen} and Borel's computation of the stable real cohomology of arithmetic groups \cite{borel}, the higher algebraic $K$-groups $K_{4m}(\mathbb{Z})$ are finite abelian groups for all integers $m \ge 1$. Their structure is intimately tied to classical cyclotomic arithmetic: through the $2$-primary calculation of Rognes and Weibel \cite{rw} and the odd-primary Quillen--Lichtenbaum isomorphism established via the Rost--Voevodsky theorem \cite{weibel}, the group $K_{4m}(\mathbb{Z})$ has trivial $2$-primary torsion for every $m \ge 1$, while for an odd prime $\ell$ its $\ell$-primary part is governed by second \'etale cohomology of $\mathbb{Z}[1/\ell]$ with twisted $\ell$-adic coefficients and hence relates directly to the $\omega^{-2m}$-isotypic component of the $\ell$-class group of the maximal real subfield $\mathbb{Q}(\zeta_\ell)^+$ \cite{kurihara}. In particular, Vandiver's conjecture predicts that $K_{4m}(\mathbb{Z}) = 0$ for every integer $m \ge 1$.

The first two cases are known. Rognes proved \(K_4(\mathbb Z)=0\), and Dutour
Sikiri\'c, Elbaz-Vincent, Kupers and Martinet proved \(K_8(\mathbb Z)=0\)
\cite{rognes,dekm}.

The pointwise Selmer bound used here was introduced by Alp\"oge and Claude \cite{alpoge} in the course of their work on Dirichlet $L$-functions and unitary automorphic varieties. Specializing their deformation-theoretic construction to an auxiliary imaginary quadratic field $K$ of class number one, a nonvanishing odd prime divisor $\ell$ of $|K_{4m}(\mathbb{Z})|$ (outside a small explicit set of excluded primes) gives rise to a nontrivial element of a strict global Selmer group, and their pointwise multiplicity bound controls the length of this Selmer group at any chosen unramified Frobenius element $\sigma \in \mathrm{Gal}(\overline{K}/K)$ in terms of a finite collection of pairwise non-isomorphic admissible three-dimensional conjugate-self-dual cuspidal witnesses and two-dimensional classical modular witnesses. The witness set can depend on the test Frobenius \(\sigma\), and candidate primes are excluded probe by probe. Once the Galois-cohomological specialization to $K_{4m}(\mathbb{Z})$ and the exhaustiveness of the discrete unitary and classical modular comparison spaces are established, the vanishing of $K_{4m}(\mathbb{Z})$ at a given weight $2e = 4m$ reduces to exhibiting finite exact integer Hecke determinants whose greatest common divisor across valid probes has no remaining admissible prime factors.

Theorem~\ref{thm:vanishing} assembles the proof through degree \(120\).
An \href{https://gitlab.com/HermannWeyl2026/pointwise-hecke-certificates/-/tree/fabdbee9a6126411f35de7d9e881c38579be3c40}{earlier version}
proved vanishing in degrees \(12,16,20,24,28,32\).
A \href{https://gitlab.com/HermannWeyl2026/pointwise-hecke-certificates/-/blob/fabdbee9a6126411f35de7d9e881c38579be3c40/UPDATES.md}{subsequent repository supplement}
recorded the four cases \(108,112,116,120\).
The present manuscript includes those cases in a single proof for all
multiples of four through \(120\).
Pintar's preprint gives exact Hecke certificates through degree \(104\)
and states its vanishing result subject to the strict Selmer comparison
\cite{pintar,pintararchive}. We use part of the archived arithmetic and
identify its role in the proof below. The present certificates use
\(\mathbb Q(\sqrt{-3})\), \(\mathbb Q(\sqrt{-7})\), and \(\mathbb Q(i)\).
In degrees \(108,112,116,120\) the final exclusion uses the Gaussian
field together with a proof transfer in the pointwise Selmer input
\cite{gaussian}.

\providecommand{\Q}{\mathbf Q}
\providecommand{\Z}{\mathbf Z}
\providecommand{\C}{\mathbf C}
\providecommand{\F}{\mathbf F}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\disc}{\operatorname{disc}}

\begin{theorem}\label{thm:vanishing}
For every integer \(1\le m\le30\), one has \(K_{4m}(\Z)=0\).
\end{theorem}

The cases \(m=1,2\) are due to Rognes and to Dutour
Sikiri\'c, Elbaz-Vincent, Kupers and Martinet, respectively
\cite{rognes,dekm}. Put \(e=2m\).
The proof for \(3\le m\le30\) uses the same strict Selmer comparison
at every weight. The certificate ranges are given below.

\section{The pointwise Selmer input}
\label{sec:selmer}

Let \(e\ge 2\) be even, let \(\ell>2^{31}\) be a prime with
\(2e<\ell-1\), and put \(M=\Q_\ell/\Z_\ell(-e)\). Denote by
\(S_\ell(e)\) the subgroup of \(H^1(\Q,M)\) of classes unramified at
all finite places and locally trivial at 2 and \(\ell\).

\begin{proposition}\label{prop:selmer}
The \(\ell\)-primary part of \(K_{2e}(\Z)\) vanishes if and only if
\(S_\ell(e)=0\).
\end{proposition}

\begin{proof}
The local condition at 2 is automatic for an unramified class with
coefficients in \(M\). Its local group is the quotient of \(M\) by
multiplication by \(2^{-e}-1\), which is surjective on \(M\).
Set \(V=M[\ell]\). Both global and \(\ell\)-local invariants of \(M\)
vanish since the corresponding residual cyclotomic characters to the
power \(-e\) are nontrivial. The multiplication-by-\(\ell\) sequence
thus identifies \(S_\ell(e)[\ell]\) with the classes in \(H^1(\Q,V)\)
unramified outside \(\ell\) and locally trivial there. Away from
\(\ell\), inertia acts trivially and the cohomology maps on inertia
are injective for \(V\hookrightarrow M\).

Restriction to \(\Q(\zeta_\ell)\) identifies these classes with the
equivariant homomorphisms from its ideal class group to \(V\).
Inflation--restriction applies since the degree is \(\ell-1\).
The unique prime above \(\ell\) is principal, so the Hilbert class
field splits there. For \(\omega\) the Teichm\"uller character, the
resulting space is the dual of the \(\omega^{-e}\)-component modulo
\(\ell\). For any odd \(\ell\), the Quillen--Lichtenbaum comparison
identifies \(K_{2e}(\Z)/\ell\) with
\(H^2_{\mathrm{et}}(\Z[1/\ell],\mu_\ell^{\otimes(e+1)})\).
Kummer theory over \(\Q(\zeta_\ell)\) and Galois invariants identify this
cohomology with the \(\omega^{-e}\)-component of the class group modulo
\(\ell\). Inverting the principal prime above \(\ell\) leaves the class
group unchanged \cite[VI, Corollary 8.3 and proof of Theorem 10.9]{weibel}.
Finiteness of \(K_{2e}(\Z)\) and the fact that every nonzero
\(\ell\)-primary group has nonzero \(\ell\)-torsion give the assertion.
\end{proof}

We use \nolinkurl{UpperTheory.V.Z.J.OneCharU_s} for the trivial
character of modulus \(N=2\) and coefficient ring \(\Z_\ell\), over
\(E_d=\Q(\sqrt{-d})\), \(d\in\{3,7\}\). The definition appears in
\nolinkurl{NumberU3US.lean}. In \nolinkurl{SmallClassNumbers/CorGKOf.lean},
\nolinkurl{corGK_of} passes the proof of this statement, constructed by
\nolinkurl{oneCharU_of_katoTwoW_rig_admI_automorphy}, into the height-bound
argument. We use that argument's input term. The outer theorem
\nolinkurl{corGK} supplies the same \nolinkurl{HypothesesH'} input by
\nolinkurl{published_hypotheses_from_patching_alt} applied to
\nolinkurl{litN} and \nolinkurl{SR.descWeak} \cite{alpoge}.
The conditions \nolinkurl{GD} hold here. The fields have class number
one by the Minkowski bound \(2\sqrt d/\pi<2\), have odd discriminant,
and neither is contained in the
\(\ell\)-cyclotomic field since it ramifies at \(d\ne\ell\).
The remaining weight condition is \(\ell-1\nmid 2e\).
The identifications \nolinkurl{vlen_one}, \nolinkurl{exists_coef}, and
\nolinkurl{len_eq_zero_iff} in \nolinkurl{SmallClassNumbers/} give the
strict Selmer group above and its length over \(\Z_\ell\).

For \(\sigma\in G_{E_d}\), write
\[
 t(\sigma)=1+\chi_\ell(\sigma)^e+\chi_\ell(\sigma)^{-e}.
\]
If every admissible difference \(\tr\rho(\sigma)-t(\sigma)\) is an
\(\ell\)-adic unit, the estimate gives \(S_\ell(e)=0\). The two
predicates are \nolinkurl{Adm3U_s} at level parameter 2 and
\nolinkurl{Adm2A} at level parameter \(2d\). We fix the comparison
isomorphism \(\iota:\overline{\Q}_\ell\simeq\C\) and read Hecke
values in the coefficient field using \(\iota^{-1}\).

For a rational prime \(q\ne\ell\) split in \(E_d\), we take geometric
Frobenius at one chosen place over \(q\). Its target after multiplication
by \(q^e\) is \(1+q^e+q^{2e}\). Suppose integers \(U_q,C_q\) have the
property that a nonunit difference in the first or second branch implies
\(\ell\mid U_q\) or \(\ell\mid C_q\), respectively. A nonzero Selmer
group then implies that \(\ell\) divides every \(U_q C_q\). This follows
from the contrapositive of the pointwise estimate separately at each
\(q\). We use the resulting certificate
\begin{equation}\label{eq:gcd}
 \ell\mid \gcd_{q\in\mathcal Q}|U_q C_q|.
\end{equation}
The product is formed before taking the gcd because the branch that
can account for the nonunit difference can vary with \(q\). The pointwise
statement accepts every \(\sigma\in G_{E_d}\). In particular the choice
at \(q=2\) below is permitted, once unramifiedness has been checked
in both branches.
Hart--Harvey--Ong verify Vandiver for the odd primes below \(2^{31}\)
\cite{hart}. Since \(e\) is even, this kills the class-group component
in question at all these primes by the same Kummer comparison.
For even \(e\), the 2-primary part is zero \cite[VI, Corollary 9.8]{weibel}.

\section{The classical branch}\label{sec:classical}

For \nolinkurl{Adm2A}, the representation is \(1\oplus W|_{G_{E_d}}\).
By \nolinkurl{AutNewformW.lean}, the twist \(V_f=W\chi_\ell^{-e}\)
is attached to a weight \(2e+1\) newform \(f\).
The cofinite comparison in \nolinkurl{Newform.Att} identifies the
semisimplified Galois system by Chebotarev. At any good split prime \(q\),
\begin{equation}\label{eq:classic-normalization}
 q^e(\tr\rho(\sigma)-1)=a_q(f).
\end{equation}

Away from \(\ell\), the condition \nolinkurl{IsDiagOn} in
\nolinkurl{LevelAway} gives a direct sum of inertia characters
factoring through the action on \(\mu_{2d}\).
Since \(\Q(\mu_{2d})=\Q(\mu_d)\), inertia at 2 acts trivially.
At \(d\), the representation has finite tame inertia and zero
Weil--Deligne monodromy.
At \(\ell\), \nolinkurl{LevelAt} gives two quotient characters of
\(V_f\) which are unramified twists of \(1\) and \(\chi_\ell^{-2e}\).
The quotients are crystalline. By classical local--global compatibility
\cite{carayol,saito}, the representation is potentially semistable.
Exactness of the Weil--Deligne functor gives trivial inertia and two
Frobenius slopes differing by \(2e\), since continuous unramified
twists have unit Frobenius eigenvalues. Monodromy maps between slopes
differing by 1, so it vanishes. This leaves a conductor dividing \(d^2\).

For \(d=3\), the determinant inertia has order at most 2. Odd weight
forces nebentypus \(\chi_{-3}\), so exactly one inertia character at 3
is nontrivial. Thus \(f\) has level 3. The branch evaluation at \(q\)
is
\[
 C_q=\det\big((1+q^{2e})I-T_q\mid S_{2e+1}(\Gamma_0(3),\chi_{-3})\big).
\]
For \(d=7\), twist by the inverse of a Dirichlet character modulo 7
which realizes one of the inertia characters. In the resulting newform
\(g\), at most one inertia character at 7 is nontrivial, so its level
divides 7. Its nebentypus is odd because the weight is odd. Thus its
nebentypus \(\eta\) is one of the three odd characters modulo 7.
This twist has value at 2 of order dividing 3, since 2 has order 3
modulo 7. Consequently \(a_2(f)^3=a_2(g)^3\). A nonunit trace
difference for \(f\) implies divisibility by \(\ell\) of
\[
 C_2=\prod_{\eta(-1)=-1}
       \operatorname{Norm}_{\Q(\eta)/\Q}
       \det\big((1+2^{2e})^3 I-T_2^3
             \mid S_{2e+1}(\Gamma_0(7),\eta)\big).
\]
The norm is taken on the determinant over the character field. The
product covers every possible twist, and raising to the third power
is used only as a necessary congruence.

\section{The rank-three branch}\label{sec:unitary}

For \nolinkurl{Adm3U_s}, the twist \(r=\rho\chi_\ell^{-1}\)
is attached to a conjugate-self-dual regular algebraic cuspidal
representation \(\Pi\) of \(\mathrm{GL}_3(\mathbf A_E)\).
The lemma \nolinkurl{admissible_twist_cyclotomic} in
\nolinkurl{FrobeniusTraceCountBoundOfCmEigensystemCount.lean}
uses the level and unramifiedness conditions of \nolinkurl{Adm3U_s}
to give the twisted weight list \((e-1,-1,-e-1)\).
Continuity gives the \nolinkurl{WitA} witness through
\nolinkurl{IsAutCsdA}. With the \nolinkurl{Hypotheses'} projection of
the same published input package, \nolinkurl{levelKA_alt} in
\nolinkurl{KeepLevel.lean} gives \nolinkurl{SigK} and
\nolinkurl{FrobEig}. The \nolinkurl{infOf} in
\nolinkurl{IsoOfFrob.lean} adds 1 in rank three, giving the
infinitesimal character \((e,0,-e)\) at the complex place. At
finite places away from 2, the fixed-vector condition in
\nolinkurl{SigK} gives principal congruence level 2, which there
is maximal compact. At places above 2, \nolinkurl{LevelAway}
uses \(\mu_2\), so inertia acts trivially. The Weil--Deligne
comparison there gives trivial inertia and zero monodromy and
hence sphericity. Thus \(\Pi\) is spherical at
every finite place. Its finite local parameters are tempered by
\cite[Theorem 1.2]{caraiani}.

\subsection*{The definite packet and its sign}

Let \(G\) be the unitary group of the positive definite standard
Hermitian form on \(E^3\). It is a pure inner form of the quasi-split
group, and it is quasi-split at the finite places \cite[Section 0.4]{kmsw}.
By archimedean purity \cite[p.~144, citing Lemme 4.9 of the
earlier purity paper]{clozel} and the given infinitesimal character,
\(\Pi_\infty\) has
parameter with characters \((z/\bar z)^e,1,(z/\bar z)^{-e}\).
These are distinct conjugate-self-dual characters trivial on
\(\mathbf R^\times\), hence their parameter has conjugate-orthogonal
sign. Mok's criterion for standard global base change applies to
these three characters \cite[Corollary 2.5.9]{mok}. Its localizations
use the same \(L\)-embedding \cite[Proposition 1.3.3]{kmsw}.
The compact real member has highest weight \((e-1,0,1-e)\), obtained
by subtracting the half sum \((1,0,-1)\) of the positive roots.
At split places take the spherical member prescribed by the
corresponding \(\mathrm{GL}_3\) representation. At nonsplit
unramified places \(I_E=I_{\Q_v}\) locally, so the localized
parameter is unramified and has a hyperspecial spherical member.

\subsection*{A member at the ramified prime \(d\)}

Let \(F=\Q_d\) and \(L=E\otimes_\Q F\). Write \(K\) for the
stabilizer of the standard self-dual \(\mathcal O_L\)-lattice.
Let \(K^+\) be the kernel of the determinant sign in its
reduction modulo the uniformizer. The image of \(-I\) has
sign \(-1\). In a Witt basis the dual involution is
\(g\mapsto Jg^{-t}J^{-1}\) with \(J\) symmetric and antidiagonal.
The restricted local parameter on \(W_L\) is unramified with
zero monodromy. It suffices to consider \(W_F/I_L\simeq
C_2\times\Z\). Indeed, inertia contributes \(I_F/I_L=C_2\)
and a Frobenius in \(W_L\) maps to a generator of the infinite
cyclic quotient because the residue degree is 1.

For the nontrivial generator \(s\) of \(C_2\), let \((S,s)\)
be the image. Its square is trivial in the matrix factor, so
\(SJ\) is symmetric and nondegenerate. A dual-group conjugation
makes \(S=I\). The Frobenius matrix then preserves \(J\) and is
semisimple, so an orthogonal change of basis puts it in the form
\(\operatorname{diag}(a,\varepsilon,a^{-1})\), with
\(|a|=1\) and \(\varepsilon=\pm1\).

This parameter comes from the Borel torus
\(T(F)=\{\operatorname{diag}(u,v,\bar u^{-1})\}\cong
 L^\times\times U(1)(F)\). Use the unramified \(L^\times\)
character with Frobenius value \(a\) and the trivial or residue
sign character on \(U(1)\) as prescribed by \(\varepsilon\).
The sign character pulls back under Hilbert 90 to the
unramified quadratic character of \(L^\times\), since a unit
has ratio to its conjugate congruent to 1 and a uniformizer
has ratio congruent to \(-1\). For the standard torus embedding,
the involution on the dual diagonal torus is
\((x,y,z)\mapsto(z^{-1},y^{-1},x^{-1})\). A torus cocycle on
\(s\) has first and third coordinates equal, and a diagonal
conjugation with entries \((u,v,w)\) multiplies these coordinates
by \((uw,v^2,uw)\). It can thus be made trivial on \(s\);
the parameters agree on both generators.

The torus character is trivial on \(B(F)\cap K^+\). Indeed,
the \(L^\times\) coordinate is a unit there and
the central coordinate's residue equals the determinant sign.
The standard self-dual lattice stabilizer acts transitively on
isotropic lines, since any primitive isotropic vector of the
lattice extends to an integral hyperbolic pair. For this
extension choose a partner with pairing 1 and subtract half its
norm times the first vector. The residual rank-one lattice
has the unit norm class determined by the determinant. This
gives \(G(F)=B(F)K\), and also \(G(F)=B(F)K^+\) because
\(-I\in B(F)\) represents the other coset. The normalized
principal series has a nonzero \(K^+\)-fixed vector. Tempered
parabolic induction and exactness of compact invariants give a
member of the required packet with such a vector
\cite[Proposition 4.7.1]{kmsw}.

\subsection*{Global occurrence and normalization}

Take the restricted tensor product of the selected local members.
The global parameter is simple and generic, since its standard
base change is cuspidal. The product of the local enhancements
is trivial on the dual center by the product formula for the
global pure inner twist. The component group modulo this center
is trivial for a simple parameter. The multiplicity
formula for generic parameters on pure inner forms puts this
tensor product in the discrete spectrum of \(G\)
\cite[Section 1.7 and Theorem 5.0.5]{kmsw}. At the complex
coefficient representation of highest weight \((e-1,0,1-e)\), the
central element \(-I\) acts trivially. Its diagonal rational
image is in all the other finite lattice stabilizers, and
represents the other coset at \(d\). Consequently the space and its
Hecke action away from \(d\) agree with those for the full lattice
level at \(d\). This compares the branch with the full definite
lattice spectrum.

Write \(T_q\) for the unnormalized split double coset of
\(\operatorname{diag}(q,1,1)\), with volume one on the local
compact subgroup. Its Satake transform is \(q\) times the sum
of the three normalized Satake parameters. More precisely,
\nolinkurl{FrobEig} compares geometric Frobenius on \(r\) with
\nolinkurl{algSat} of these parameters, which introduces the
factor \(q\) in rank three. Since
\(r(\sigma)=q\rho(\sigma)\) for geometric Frobenius \(\sigma\),
the needed normalization is
\begin{equation}
  q^e\tr\rho(\sigma)=q^{e-1}T_q.
\label{eq:unitary-normalization}
\end{equation}
The scalar on the right denotes the eigenvalue on the corresponding
definite form. Exchanging the two split directions exchanges the
two reciprocal Satake choices. The computations specify the direction or coefficient embedding used.

\section{Determinant certificates}\label{sec:certificates}

Put \(u_q=1+q^e+q^{2e}\). On the definite lattice space of
Section~\ref{sec:unitary}, let \(U_q\) be the determinant of
\(u_q I-q^{e-1}T_q\), with a coefficient-field norm when needed.
Equation~\eqref{eq:unitary-normalization} gives its required
divisibility property. The Hecke operators at \(q\ne\ell\) preserve
the \(\ell\)-integral polynomial lattices of forms: each matrix
relating Hecke translates to lattice-class representatives has
integral \(\ell\)-component, since the representatives are supported
away from \(\ell\). In particular the other factors of the unitary
determinant are integral at the chosen place. Reduction of this
integral operator suffices for a compatible choice of \(\iota\) and
split place. The classical determinants of Section~\ref{sec:classical}
give the other divisibility property. Both determinants use the full
spaces of forms.

\subsection*{The Eisenstein field}

Every positive definite unimodular Eisenstein Hermitian lattice
of rank at most three has an orthonormal basis. In rank \(n\) its
underlying real lattice has covolume \((\sqrt3/2)^n\).
Blichfeldt's Hermite bound in dimension \(2n\) bounds its least norm by
\(\tfrac{\sqrt3}{\pi}\Gamma(n+2)^{1/n}<2\) for \(1\le n\le3\).
The norm is a positive integer, so a norm-one vector splits off.
Induction gives a single class, with stabilizer
\(\mu_6^3\rtimes S_3\).

The coefficient representation is the quotient of the
bidegree-\((e-1,e-1)\) polynomial space by multiples of
\(x\cdot y\), where \(x\) and \(y\) carry the standard and
dual actions. A monomial passes the diagonal stabilizer
test when its two exponent vectors coincide coordinatewise
modulo 6. Symmetrizing over the permutations and subtracting the
orbit count in bidegree \((e-2,e-2)\) gives the invariant dimension.

For \(q=7,13,19\) there are \(q^2+q+1\) neighbors in a single
split direction. We enumerate integral Eisenstein matrices
\(A\) satisfying \(A^*A=qI\) and
\((\det A)=(q\overline\pi)\), where \(q=\pi\overline\pi\).
At \(\pi\) the row lattice is the inverse image of a plane
modulo \(\pi\). Its row lattice at \(\overline\pi\) is determined by
Hermitian duality. Thus coincident planes give matrices differing
by a left integral unitary automorphism. The \(q^2+q+1\)
distinct representatives \(g=A/\overline\pi\) exhaust the left
cosets for the split double coset of type \((0,0,1)\) at \(\pi\).
Inverting them gives right cosets for that type at \(\overline\pi\):
the two split component matrices are inverse transposes.
In the polynomial convention
\((\rho(g^{-1})P)(x,y)=P(gx,\overline{g}y)\),
the scaled Hecke action therefore sums \(P(Ax,\overline A y)\),
since the two denominators produce \(q^{e-1}\). Exchanging the
variables exchanges the split places. We take geometric Frobenius in
the direction of the operator used in the determinant.

Let \(E\) be the evaluation matrix of the invariant basis and \(B_q\)
its evaluation after the scaled Hecke action. In degrees 12 and 16
the evaluations are at incidence pairs \(x\cdot y=0\). For the
higher degrees the code computes invariant polynomials in the kernel of
\(\sum_i\partial_{x_i}\partial_{y_i}\). In characteristic zero this
harmonic subspace is a direct complement to the multiples of \(x\cdot y\)
of the same bidegree, so one can evaluate at arbitrary pairs.
The rank check for \(E\) verifies that the selected evaluations
determine the matrix. Then
\[
 U_q = \det(u_q E-B_q)/\det E
\]
up to the norm described above. We evaluate the determinant over
\(\Q(\omega)\), with \(\omega^2+\omega+1=0\), and check that
\(E\) is nonsingular and the final certificate is a nonzero integer.
For degree 12 the single row \(q=7\) suffices, and both split
directions give the same unitary evaluation. The classical matrices
are computed with PARI/GP.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrl}
\toprule
Degree & Unitary dimension & Largest prime factor & Auxiliary primes \\
\midrule
12 & 1 & \(271\) & \(7\) \\
16 & 3 & \(13687\) & \(7,13,19\) \\
20 & 6 & \(9496386083\) & \(7,13,19\) \\
24 & 8 & \(300455201\) & \(7,13,19\) \\
28 & 14 & \(42800473\) & \(7,13,19\) \\
32 & 21 & \(25078104767246023\) & \(7,13,19\) \\
\bottomrule
\end{tabular}
\caption{Largest prime factors of the product gcd in the first field.
In degrees 20 and 32 the displayed prime is the only factor above
\(2^{31}\).}\label{tab:first}
\end{table}

For example, in degree 12 the absolute evaluations are
\[
 U_7=13841246952,\qquad
 |C_7|=2651744832098840875904898134016.
\]
Their product is
\(2^{15}3^{19}\cdot 7\cdot 13^5\cdot37\cdot43^3\cdot47^3\cdot61\cdot271^3\).
In degree 16 the gcd is
\(2^{29}3^{31}\cdot23^3\cdot401^3\cdot809\cdot13687^3\).
The exact determinant inputs, including the interpolation matrices
in degrees 20 through 44, are recorded in the computation data.

\subsection*{The second field}

For each surviving degree--prime pair we use
\(E_7=\Q(\sqrt{-7})\) and \(q=2\). The complete lattice space
has the two classes of Loeffler \cite[Section 3]{loeffler}, with
stabilizers of orders 48 and 336. In their order with the standard
lattice first, the directed neighbor counts by source class are
\(\left(\begin{smallmatrix}6&1\\7&0\end{smallmatrix}\right)\).
Write \(\alpha=(1+\sqrt{-7})/2\) and choose the split place
\((\alpha)\). For the standard-to-standard blocks the code enumerates
integral norm-two matrices of determinant ideal \((2\alpha)\).
The associated left representatives \(A/\bar\alpha\) have local
Smith type \((0,1,1)\) at \((\alpha)\). Their inverses give the
desired right cosets after multiplication by the rational norm-one
scalar \(\alpha/\bar\alpha\), which acts trivially on the coefficient
space. The seventh neighbor corresponds to the plane
\(x_1+x_2+x_3=0\) modulo \(\alpha\), as in Loeffler's representative.
Conjugating its reverse changes the split direction back to
\((\alpha)\). The isometry between the conjugate second lattice
and the second lattice transports that neighbor, whose stabilizer
orbit gives all seven neighbors from the second class.

We evaluate \(u_2 I-2^{e-1}T_2\) over the appropriate residue
field using invariant polynomial evaluation in each class.
The harmonic decomposition reduces in these characteristics,
since the integers in its contraction formulas are smaller than
\(\ell\). Reynolds projection then gives the reduced invariant
spaces, since the stabilizer orders are units. The interpolation
script checks full rank of both basis matrices.
For the degree-20 coefficient prime the embedding sends \(\alpha\)
to \(5933519184\). In degree 32 the coefficient prime is inert and
the computation uses the quadratic residue extension defined by
\(X^2-X+2\).
PARI/GP verifies primality and these splitting conditions.

\begin{table}[htbp]
\centering
\begin{tabular}{lrr}
\toprule
 & Degree 20 & Degree 32 \\
\midrule
Coefficient prime & \(9496386083\) & \(25078104767246023\) \\
Unitary dimension & \(42+6\) & \(171+25\) \\
Unitary determinant residue & \(2342810344\) & \(6640293546618052\) \\
Classical norm residue, label 3 & \(6984862563\) & \(10722217279758814\) \\
Classical norm residue, label 5 & \(6984862563\) & \(10722217279758814\) \\
Classical norm residue, label 6 & \(4335977407\) & \(2808906210861363\) \\
\bottomrule
\end{tabular}
\caption{Second-field tests at \(q=2\). The labels are the three
odd Conrey characters modulo 7.}\label{tab:second}
\end{table}

\subsection*{Degrees 36, 40 and 44}

The first-field product gcd at \(q=7,13,19\) leaves exactly the
five degree--prime pairs in Table~\ref{tab:higher} above \(2^{31}\).
The table also records the full second-field unitary determinant
\(\det(u_2 I-2^{e-1}T_2)=\det(u_2 E-B)/\det E\) modulo each
coefficient prime. Here \(E\) is the interpolation matrix and
\(B\) gives the scaled Hecke images at the same interpolation points.
In row 44a the coefficient prime is inert in \(E_7\), and we work
in the quadratic residue extension as in degree 32. The ratio is
in the prime field. The other four rows use a split embedding.
Both determinants in the ratio are nonzero in every row.

\begin{table}[htbp]
\centering\footnotesize
\begin{tabular}{@{}rlll@{}}
\toprule
Case & Coefficient prime & Dimension & Unitary determinant residue \\
\midrule
36 & \(8361790201\) & \(243+35\) & \(3467204692\) \\
40a & \(9496386083\) & \(333+47\) & \(908674711\) \\
40b & \(552972895573825165951583191\) & \(333+47\) & \(85428122235038989490417844\) \\
44a & \(80348736972167\) & \(444+64\) & \(56828095791580\) \\
44b & \(2789260013036301774436972122687974510453\) & \(444+64\) & \(357678363191676053912554641391631049234\) \\
\bottomrule
\end{tabular}
\caption{Remaining first-field primes and second-field unitary residues.}
\label{tab:higher}
\end{table}

For the classical branch, Table~\ref{tab:higher-classical} records
the norms for the three odd Conrey characters at the same place.
All three are units for each of the five pairs.

\begin{table}[htbp]
\centering\footnotesize
\begin{tabular}{@{}rll@{}}
\toprule
Case & Classical norm residue, labels 3 and 5 & Classical norm residue, label 6 \\
\midrule
36 & \(8181193617\) & \(3335911324\) \\
40a & \(2244264181\) & \(4059375594\) \\
40b & \(503022199228338636276645181\) & \(318255366397901930444512081\) \\
44a & \(75028249770260\) & \(22087277861651\) \\
44b & \(2364521795302586297694936185670312568075\) & \(2332500817079050231561332627243374487900\) \\
\bottomrule
\end{tabular}
\caption{Second-field classical norms at \(q=2\), in the order of
Table~\ref{tab:higher}. The two labels in the middle column have
the same residue in every row.}
\label{tab:higher-classical}
\end{table}

A second implementation in PARI/GP reconstructs the two lattice
classes, their stabilizers and their directed neighbors from the
standard lattice. It constructs the representation by Reynolds
averaging on incidence pairs \(x\cdot y=0\) and reproduces the
unitary determinant residues in Tables~\ref{tab:second}
and~\ref{tab:higher}. The determinant calculations from the
exported matrices give the same residues in PARI/GP and FLINT.

\subsection*{The degrees from \(12\) through \(44\)}

\begin{proof}[Proof for \(3\le m\le11\)]
Write \(e=2m\). The 2-primary part and the odd primes below \(2^{31}\)
are handled in Section~\ref{sec:selmer}. For any remaining prime
\(\ell>2^{31}\), the bound \(2e<\ell-1\) holds. If the \(\ell\)-primary
part is nonzero, Proposition~\ref{prop:selmer} gives \(S_\ell(e)\ne0\).
The spectral comparisons in Sections~\ref{sec:classical}
and~\ref{sec:unitary} then make \(\ell\) divide the first-field product
gcd in~\eqref{eq:gcd}. Table~\ref{tab:first} rules this out in degrees
12, 16, 24 and 28. Tables~\ref{tab:second} and~\ref{tab:higher}
list all surviving degree--prime pairs.
For each pair, Tables~\ref{tab:second}, \ref{tab:higher}
and~\ref{tab:higher-classical} give unit determinants in both
branches at the same auxiliary prime \(q=2\) over \(E_7\).
The pointwise estimate now gives \(S_\ell(e)=0\), a
contradiction. This exhausts the prime divisors of the finite group.
\end{proof}

\paragraph{Lean verification.}
Lean checks the degree-12 product and the degree-16 gcd from
recorded characteristic polynomials. In degrees 20, 24, 28, 32,
36, 40 and 44, it checks the gcd identities from recorded determinant
evaluations. In the second field, Lean~4.33.1 checks invertibility
of the assembled \(u_2 E-B\) in degrees 32 and 36 and at both
degree-40 coefficient primes. It also checks the two blocks of \(E\)
in degrees 32 and 36. These certificates concern the finite arithmetic.
We located
the upstream pointwise estimate by source inspection. A separate Lean
replay of its wrapper awaits the matching compiled archive.

\section{Coverage at inert primes}\label{sec:inert}
Write \(F_d=\Q(\sqrt{-d})\) for \(d=3,7\) and \(F_4=\Q(i)\).
All primes \(\ell\) requiring a certificate satisfy \(\ell>2^{31}\).
The finite test at an auxiliary rational prime \(q\) inert in \(F_d\)
uses one Frobenius element, the square of a rational Frobenius at \(q\).
We use the same geometric convention as in Section~\ref{sec:unitary}.
Its three-dimensional scaled trace target is
\(1+q^{2e}+q^{4e}\).

\subsection{The spherical operator and its two signs}
Let \(A_q\) be the distance-two operator on hyperspecial vertices of
the unramified unitary building. The two vertex degrees are \(q^3+1\)
and \(q+1\), so the operator has degree \(q^4+q\).
With a ray toward one end of the tree, the counts on its three
horospheres are \(1,q-1,q^4\). Indeed the one intermediate neighbor
toward the end gives one path continuing toward the end and \(q-1\)
returning to the original height. The other \(q^3\) intermediates give
\(q^4\) paths away. Multiplication by the square root of the Borel
modulus in the Satake transform balances the two extreme coefficients
to \(q^2\). Under standard base change the squared parameter has
eigenvalues \(z,1,z^{-1}\). Thus \(A_q\) has eigenvalue
\(q^2(z+z^{-1})+(q-1)\), and the integral test is
\[
  u_q^-I-q^{2e-2}A_q,\qquad
  u_q^-:=q^{4e}+(q-1)q^{2e-2}+1.
\]
Here the superscript is used for the target in the negative-space
test. The same shift applies on the full space.

On the bidegree polynomial model use the linear involution \(S\)
which swaps the standard and dual variables and sends a lattice to
its conjugate. It commutes with \(A_q\), because conjugation
preserves the unique place over \(q\) and permutes its neighbors.
For a stable cuspidal base change \(\Pi\) with
\(\Pi\not\simeq\Pi^\vee\), the spaces for \(\Pi\) and
\(\Pi^c\simeq\Pi^\vee\) are distinct. This follows from the
global Hecke eigensystem and strong multiplicity one on
\(\mathrm{GL}_3\). If \(v\) is a vector of the first eigensystem,
\(v-Sv\) is a nonzero vector of the negative space with the same
\(A_q\)-eigenvalue. The determinant on that space, denoted \(U_q^-\),
therefore detects the congruence for this branch at the single
Frobenius. The negative space and its Hecke action have an integral
model at \(\ell\) using the idempotent \((1-S)/2\) and the
stable polynomial lattices already described. No residual
independence of \(v\) and \(Sv\) is needed: the characteristic-zero
eigenvalue belongs to the negative-space polynomial.

\subsection{Classical Type II at an inert prime}
Use \(W\) in the source \(\mathrm{Adm2A}\) predicate. The modular
two-dimensional representation is \(W\chi_\ell^{-e}\), of
weight \(2e+1\). The conductor argument of
Section~\ref{sec:classical} remains valid when the probe is inert.
If \(g\) is the newform after the permitted Dirichlet twist, with
nebentypus \(\eta\), its squared rational Frobenius has trace
\(a_q(g)^2-2\eta(q)q^{2e}\) in the normalization of the classical
Hecke polynomial. The untwisted target for that trace is
\(q^{4e}+1\). Over \(F_3\) the level-three representation itself
is used, so the polynomial tested is
\[
 a_q(g)^2-(q^{2e}-1)^2.
\]
Over \(F_7\) the reducing twist has conductor dividing \(7\).
At \(q=3\) its value on the squared Frobenius is a cube root of
unity. Taking third powers in the necessary trace congruence gives
\[
 \big(a_3(g)^2-2\eta(3)3^{2e}\big)^3
       \equiv (3^{4e}+1)^3.
\]
The determinants are taken over the full weight-\(2e+1\),
level-seven spaces of all three odd nebentypus characters, with
a norm when the coefficient field is nontrivial.

Over \(F_4\) retain the source predicate \(\mathrm{Adm2A}(\iota,e,8,\rho)\).
The two inertial characters at \(2\) factor through
\(\operatorname{Gal}(\Q(\mu_8)/\Q)\).
Twist by the inverse of one of them, extended as a Dirichlet
character modulo \(8\). It is quadratic or trivial, so its value
on the squared Frobenius at \(3\) is \(1\). Following the twist,
one inertia character at \(2\) is trivial and the other has
conductor dividing \(8\). Inertia away from \(2,\ell\) is
trivial, and the two flag quotients at \(\ell\) have distinct
Weil--Deligne slopes differing by \(2e\). Exactness and local--global
compatibility give trivial Weil--Deligne inertia and zero monodromy
there, as in Section~\ref{sec:classical}. Odd weight makes the
remaining character \(\chi_{-4}\) or \(\chi_{-8}\).
The two full level-eight spaces thus cover the original predicate.
Their necessary squared-trace test is
\(a_3(g)^2\equiv(3^{2e}+\eta(3))^2\).
We denote the product of the relevant Type II determinants by \(C_q\).

\subsection{Self-dual stable base change}
For a self-dual cuspidal base change \(\Pi\), cyclic descent
gives a cusp form \(\Sigma\) on \(\mathrm{GL}_3/\Q\).
The central character of \(\Pi\) is unramified at all finite
places and trivial at infinity, where the three weights sum
to zero. It is trivial because the auxiliary field has class
number one.
The two descents differ by the quadratic character of the
base-change field. Since \(\omega_\Pi=1\), there is a unique
descent with trivial central character, and duality preserves it.
Ramakrishnan's adjoint-lift theorem yields
\(\Sigma=\operatorname{Ad}(\pi)\) for a cusp form \(\pi\)
on \(\mathrm{GL}_2/\Q\) \cite{ramakrishnan}.
The infinitesimal character \((e,0,-e)\) fixes the classical
weight of \(\pi\) to be \(e+1\). The central character has
odd parity. Local twisting does not alter the adjoint.
At primes away from the field discriminant the projective
Weil--Deligne action has trivial inertia and monodromy.
Scalar inertial characters can be removed by twists: the
character is invariant under Frobenius, hence extends to the
local Weil group, and its unit restriction extends to a
global Dirichlet character of prime-power conductor.
These twists leave only the discriminant prime in the level.

At a ramified rational prime \(r\), put \(F=\Q_r\) and let
\(E/F\) be the ramified quadratic local base change.
The projective Weil parameter factors through
\(W_F/I_E\simeq C_2\times\Z\).
If projective inertia is trivial, the determinant on units
is a square and has even parity at \(-1\). This is excluded
by odd weight once the other primes have been made unramified.
If projective inertia is nontrivial, the centralizer of its
order-two element in \(\mathrm{PGL}_2(\C)\) is the normalizer
of a torus. When Frobenius lies in the torus, the representation
is a principal series with inertia ratio the ramified quadratic
character. Twisting to trivialize one line gives conductor
\(r\) for \(r=3,7\) and conductor \(4\) for \(r=2\).

In the other case the projective image is \(C_2\times C_2\).
The two inertia lines are exchanged by Frobenius and the
Weil representation is induced from a character \(\vartheta\)
of the unramified quadratic extension \(F'/F\). On units,
\[
 \vartheta/\vartheta^\sigma=\eta_E\circ N_{F'/F},
\]
where \(\eta_E\) is the ramified quadratic character.
For \(r=3,7\) choose a generator of \(\F_{r^2}^{\times}\).
If the tame exponent of \(\vartheta\) is \(a\), this identity
gives \(a\equiv (r+1)/2\bmod(r+1)\). The exponent is even.
As \(-1\) has order two, wild inertia contributes nothing
to its value, so the determinant is even. Thus only the
principal series remains for \(F_3,F_7\).
For \(F=\Q_2\), \(E=\Q_2(i)\), the ratio is trivial on
\(1+4\mathcal O_{F'}\). On this group \(\vartheta\) descends
through the norm: the \(2\)-adic logarithm identifies the
norm with the trace on \(4\mathcal O_{F'}\), and
\(\ker\operatorname{Tr}=(1-\sigma)\mathcal O_{F'}\)
by reduction modulo \(2\) and lifting. Twist by an
extension to \(\Q_2^\times\) of the resulting character of
\(1+4\Z_2\). After twisting, \(\vartheta\) has conductor
exponent at most \(2\). The unramified quadratic induction
therefore has conductor dividing \(16\). Its determinant
character on \(\Z_2^\times\) is trivial on \(1+4\Z_2\);
odd parity makes it \(\chi_{-4}\).
The full \(S_{e+1}(\Gamma_0(16),\chi_{-4})\) includes the
principal-series forms of level \(4\).

If \(\alpha,\beta\) are Hecke roots of \(\pi\) at \(q\),
then \(\alpha+\beta=a_q\) and \(\alpha\beta=\eta(q)q^e\).
On the squared Frobenius the adjoint trace is
\[
  \left(\frac{a_q^2}{\eta(q)q^e}-2\right)^2-1.
\]
Equality with the target \(q^{2e}+1+q^{-2e}\) modulo \(\ell\)
therefore implies one of
\[
 a_q^2\equiv\eta(q)(q^e+1)^2,\qquad
 a_q^2\equiv-\eta(q)(q^e-1)^2 .
\]
Using both determinant tests gives a necessary factor \(J_q\).
It follows that at each selected inert probe a nonzero strict
Selmer group forces \(\ell\mid C_qJ_qU_q^-\).

\subsection{Gaussian compact level at \(2\)}
For \(F_4\) use the full stabilizer \(K_0\) of the standard
Hermitian lattice. Its local transitivity on isotropic lines at \(2\)
can be checked integrally. A primitive isotropic vector \(x\) has
exactly two nonzero coordinates modulo \(1+i\). Choose a vector
of even norm whose pairing with \(x\) is a unit, scale it to pairing
\(1\), and subtract half of its norm times \(x\). This produces a
hyperbolic pair in the lattice. Its unimodular rank-one complement
has norm class determined by the determinant of the original lattice.
Thus any two primitive isotropic lines are conjugate under \(K_0\),
and \(G(\Q_2)=B(\Q_2)K_0\).

For the unramified \(\mathrm{GL}_3/F_4\) local base change at \(2\),
the unitary parameter factors through \(W_{\Q_2}/I_{\Q_2(i)}\).
The nontrivial inertia element defines a symmetric form on the
dual standard space. The Frobenius in \(W_{\Q_2(i)}\) preserves
that form and has determinant \(1\), so its semisimple eigenvalues
are \(a,1,a^{-1}\). The parameter is the torus parameter of an
unramified character of \(\Q_2(i)^\times\) and the trivial
character of the central \(U(1)\). The principal series has a
one-dimensional \(K_0\)-fixed line by the Iwasawa decomposition
just proved. Exactness of compact invariants gives the spherical
constituent in this packet. The global simple stable parameter
has trivial component group modulo the center, so the same
multiplicity formula as in Section~\ref{sec:unitary} places it in
the compact lattice spectrum \cite{mok,kmsw}. At the other finite
places there is no new argument. The underlying real Gaussian
lattice has covolume one, and Blichfeldt's bound
\((2/\pi)\Gamma(n+2)^{1/n}<2\) for \(n\le3\)
gives a norm-one vector. Splitting it off recursively proves
the single-class assertion. The stabilizer is \(\mu_4^3\rtimes S_3\).

\subsection{The Gaussian specialization of the source inequality}
Only for \(e=54,56,58,60\) do we need \(\mathrm{OneCharU}_s\)
with \(F_4,N=2,\psi=1,c=\Z_\ell\). We use the source proof
with the field \(\mathrm{GD.cop}\) omitted.
Let \(\eta\) be the quadratic character of a quadratic field
with absolute discriminant \(D\).
An automorphism fixing \(\mu_D\) fixes the quadratic field,
so \(\eta\) is trivial on it (the source lemma
\texttt{eta\_killsMu}). If it fixes \(\mu_{ND}\), both
\(\mu_D\) and \(\mu_N\) are fixed. In that case the original
Dirichlet-character argument on \(\mu_N\) and the quadratic
argument on \(\mu_D\) apply separately.

These two statements replace all substantive uses of the deleted
field in the source derivation. The proof-term audit identifies
six such occurrences, including the two parallel implementations,
and nine forwards into constructors. At the six substantive
occurrences the needed conclusions are precisely positivity
of \(D\), triviality on automorphisms fixing \(\mu_D\), or the
combination of the two characters on automorphisms fixing
\(\mu_{ND}\). Retain all other fields and constructors, omitting
the forwarded proofs of coprimality. This produces the same
pointwise statement with the original \(\mathrm{Adm2A}\)
predicate and the original literature inputs. The replacement
and the full proof-term dependency audit are given in the
companion supplement \cite{gaussian}. This is a source-level
proof transfer. The finite vanishing theorem here uses that
mathematical transfer and the explicit determinants.

For the four stated weights the retained coefficient and
weight requirements hold: \(\ell>2^{31}>2e+1\), the Gaussian
class number is \(1\), and the cyclotomic \(\ell\)-field is
unramified at \(2\), whereas \(F_4\) is ramified there.
The discriminant character has conductor \(4\).
This supplies the strict Selmer test for the Gaussian probes.

\section{Assembly of the finite certificates}\label{sec:remaining}
For a nonzero \(\ell\)-primary group, with \(\ell>2^{31}\),
write \(D_{e,q}\) for the product of the factors accounting for
all branches at one chosen Frobenius in a fixed field.
Independence of the probe choices in the pointwise bound gives
\[
   \ell\mid D_{e,q}\ \text{for each selected }q,\qquad
   \ell\mid \gcd_q D_{e,q}.
\]
These are statements about rational integers (norms are taken
where needed). There is no requirement that the same admissible
representation account for two probes. If every large prime in
this gcd divides \(M_e\), a single probe in the second field
whose branch determinants are units modulo \(M_e\) excludes all
candidates. This also works for a composite \(M_e\): reduction
of a unit modulo a composite modulus at every prime divisor is
a unit.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{ccll}
\toprule
\(m\)&degrees& probes in \(F_3\) & final probe\\
\midrule
\(3\)--\(11\)&\(12\)--\(44\)& split \(7,13,19\) as needed & \(F_7\), directed split \(2\)\\
\(12\)--\(18\)&\(48\)--\(72\)& inert \(2\), split \(7\) & \(F_7\), directed split \(2\)\\
\(19\)--\(25\)&\(76\)--\(100\)& inert \(2\), split \(7\) & \(F_7\), inert \(3\)\\
\(26\)&\(104\)& inert \(2,5\) & \(F_7\), inert \(3\)\\
\(27\)--\(30\)&\(108\)--\(120\)& inert \(2,5\) & \(F_4\), inert \(3\)\\
\bottomrule
\end{tabular}
\caption{Every interval is taken in steps of four in the degree column.
The second-field test is used only if a large candidate remains.}
\label{tab:assembly}
\end{table}

\paragraph{Degrees \(48\) through \(72\).}
Both first-field probes use the full compact spectrum. Their
product gcd covers all candidates as in the lower degrees.
For the directed split probe in \(F_7\), let the scaled matrix
on the two lattice classes be
\(\left(\begin{smallmatrix} A&B\\D&0\end{smallmatrix}\right)\)
and put \(u=1+2^e+2^{2e}\). The archived moduli satisfy
\(\gcd(u,M_e)=1\). Elimination of the second class reduces the
shifted determinant test to \(u^2 I-uA-BD\).
The standard-class ranks for these seven degrees are
\(576,732,915,1125,1365,1638,1944\).
Pintar's archived single-direction matrices and logs supply the
unit tests at each modulus \cite{pintararchive}.
At rank \(1944\) over a composite modulus the recorded
right inverses certify both the evaluation matrix and the
shifted numerator. Right invertibility of a square matrix
over a commutative ring implies unit determinant.
The three classical character calculations use the same
directed Frobenius. All the large first-field factors are
covered by these moduli, as verified by the integer
reconciliation in the companion data.

\paragraph{Degrees \(76\) through \(104\).}
For \(e=38,40,\ldots,50\) use the two first-field probes above.
For \(e=52\) use the first-field product gcd at the inert probes
\(2,5\), with each product \(C_qJ_qU_q^-\) as in
Section~\ref{sec:inert}. In \(F_7\) use only the inert probe \(3\).
The compact enumeration has \(84\) neighbors per vertex; if the
standard class comes first, the counts are
\(\left(\begin{smallmatrix}76&8\\56&28\end{smallmatrix}\right)\).
Evaluate the negative-space operator at
\(u_3^-=3^{4e}+2\cdot3^{2e-2}+1\).
The computation verifies invertibility of the evaluation
matrix and of the shifted operator at the candidate modulus.
The Type II cubic test and both adjoint tests at the same
Frobenius are units as well.
The degree-\(104\) row uses the modulus with the four candidate
primes in the archive, and the rank-\(3339\) compact negative
space. All eight degrees use the original odd-discriminant
Selmer input and require no simultaneous trace hypothesis.

\paragraph{Degrees \(108\) through \(120\).}
The first field uses \(2,5\) and the same three-factor products.
The Gaussian test at \(3\) uses the two weight-\(2e+1\)
level-eight determinants, the weight-\(e+1\) level-sixteen
adjoint tests, and the compact negative-space determinant.
Use \(e=54,56,58,60\), respectively, so that the four negative
ranks are \(819,910,1015,1120\).
The companion certificates give the full first-field determinants,
their candidate supports and the second-field residues; their
unit checks are modulo the entire \(M_e\) \cite{gaussian}.
In both fields the scaling realizes the inert Satake target
of Section~\ref{sec:inert}. The integral accumulation and CRT
reconstruction of the evaluated matrices use bounds on the
absolute integer entries. For each candidate modulus, both
the interpolation determinant and the shifted determinant
are checked to be units. Hence the Gaussian specialization of
the pointwise bound excludes every remaining odd primary part.

The lower degrees are proved in Section~\ref{sec:certificates}.
The accompanying proof ledger identifies the specific arithmetic
records and distinguishes archive-based checks from independent
reconstructions.
In all cases the comparison also eliminates the odd primes below
\(2^{31}\), and the \(2\)-primary calculation applies. Since the
groups are finite and \(K_4,K_8\) are already known, this proves
Theorem~\ref{thm:vanishing}.

\subsection*{AI disclosure}
At the authors' request, Gemini and Codex examined Alp\"oge and Claude's
released Lean source and substantially assisted with the research.

\end{document}